\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Which hexahedra touch their insphere at the centroids of their faces?},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\title{Which hexahedra touch their insphere at the centroids of their faces?}
\author{Vamshi Jandhyala}
\date{30 December 2026. Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
In 1894 Lorenz Lindelöf asked which convex hexahedra circumscribe a sphere that touches every face at its centroid.
He named three: the cube, the pentagonal pyramids and a triangular bipyramid, whose shapes his memoir of 1899 fixes as
the regular pentagonal pyramid of height four times the inradius and the regular bipyramid with two trirectangular
apices. In that memoir he proved that no other example exists among five of the
seven combinatorial types of hexahedra, and left the remaining two open: two pentagons, two quadrilaterals and two
triangles, and one pentagon, two quadrilaterals and three triangles. Schoen conjectured in 1986 that the first type
has no such realisation. We prove that neither type has one, so Lindelöf's three hexahedra are the only ones. For the
second type the proof reduces to four polynomial equations, which an exact elimination shows have only a degenerate
solution in the admissible domain; that elimination is checked in Lean~4. For the first type the proof is a computer-assisted interval
certificate in five unknowns, with a second-derivative argument at one singular boundary zero.
\end{abstract}

\section{The question}

Lindelöf proved in 1869~\cite{L69} that a convex polyhedron of largest volume for its surface area, among those with
faces parallel to given planes, circumscribes a sphere (Minkowski~\cite{Mi} later gave another proof), and that when
the face directions are free the sphere touches each face at its centroid, the centre of its area. The second
condition is necessary for a maximum among polyhedra with a given number of faces, not sufficient, and
Steinitz~\cite{St27,St28} studied the gap between the two. Florian's survey~\cite[\S6]{Fl} describes this
theory; it does not mention the question below. We call a polyhedron circumscribed about a sphere that
touches every face at its centroid \emph{centroid-tangent}.

In the first volume of \emph{L'Intermédiaire des Mathématiciens}~\cite{L94}, question 113, Lindelöf named three
centroid-tangent hexahedra (the cube, the pentagonal pyramids, and a hexahedron formed by two equal regular triangular
pyramids on a common base) and asked whether any other hexahedron circumscribed about a sphere has the property. The
memoir of 1899~\cite{L99} fixes the shapes: the regular pentagonal pyramid whose height is four times the inradius,
and the regular triangular bipyramid with two trirectangular apices (\S20). No answer appeared in volumes 1--7
(1894--1900), which we searched. Lindelöf recalled the question in volume 2 (1895, p.~399), and the journal reprinted
it among unanswered questions in volume 5 (1898, p.~169).

A convex hexahedron has one of seven combinatorial types~\cite{OEIS}. We write a type by its faces:
$3^6$ (triangular bipyramid), $3^55$ (pentagonal pyramid), $4^6$ (cube), $3^24^4$, $3^44^2$, and the two below.
Lindelöf's memoir of 1899~\cite{L99} settles five of them: pyramids must be regular and doubled pyramids regular
(\S\S9 and 11), the cube is the only centroid-tangent hexahedron with six quadrilateral faces (\S16), and types
$3^24^4$ and $3^44^2$ have no centroid-tangent realisation (\S17(a), (b)). For the last two he wrote (\S17(c), (d)):

\begin{quote}
c) Figure limitée par deux pentagones, deux quadrilatères et deux triangles et d) figure limitée par un pentagone,
deux quadrilatères et trois triangles. [\dots] Quoiqu'il semble certain que ni l'une, ni l'autre de ces figures ne
saurait satisfaire aux conditions du maximum, je n'ai pas jusqu'ici, malgré plusieurs tentatives, réussi à le
démontrer d'une manière générale et rigoureuse. Je suis donc obligé de laisser à d'autres ce problème, qui paraît
avoir un certain intérêt pour compléter la théorie des hexaèdres.
\end{quote}

In \S21 he called the gap \emph{une lacune regrettable dans la théorie des maxima et minima des hexaèdres}. Schoen
\cite{Sc} stated the case of type $3^24^25^2$ as a conjecture in 1986: the hexahedron obtained from a triangular prism
by truncating one vertex ``is inscribable but not stabilizable'', that is, it circumscribes a sphere but never with
centroid tangency. The cube is the best hexahedron of all~\cite[p.~231]{Go}, \cite{FT48}; that settles the extremal problem, not the
existence of other critical points, which is what Lindelöf asked.

\section{Result}

\begin{theorem}\label{thm:main}
A convex hexahedron circumscribed about a sphere touches every face at its centroid if and only if it is similar to
the cube, to the regular pentagonal pyramid of height four times the inradius, or to the regular triangular bipyramid
whose apices are trirectangular.
\end{theorem}

Lindelöf~\cite{L99} proved the theorem for the five types other than $3^24^25^2$ and $3^34^25$. Theorem~\ref{thm:main}
therefore follows from the two results below, proved in Sections~\ref{sec:d} and~\ref{sec:c}.

\begin{theorem}\label{thm:d}
No convex hexahedron with one pentagon, two quadrilaterals and three triangles is centroid-tangent.
\end{theorem}

\begin{theorem}\label{thm:c}
No convex hexahedron with two pentagons, two quadrilaterals and two triangles is centroid-tangent.
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.95,every node/.style={font=\small},v/.style={circle,fill,inner sep=1.2pt}]
\begin{scope}
 \coordinate (v1) at (-1.293,1.780); \coordinate (v2) at (1.293,1.780); \coordinate (v3) at (2.092,-0.680);
 \coordinate (v4) at (0,-2.2); \coordinate (v5) at (-2.092,-0.680); \coordinate (a) at (0,0.95); \coordinate (b) at (0,-0.75);
 \draw[dashed,gray] (0,2.5) node[above,black]{mirror} -- (0,-2.55);
 \draw[thick] (v1)--(v2)--(v3)--(v4)--(v5)--cycle;
 \draw[thick] (a)--(v1) (a)--(v2) (a)--(b) (b)--(v3) (b)--(v4) (b)--(v5);
 \foreach \p in {v1,v2,v3,v4,v5,a,b} \node[v] at (\p) {};
 \node[above left] at (v1) {$v_1$}; \node[above right] at (v2) {$v_2$}; \node[right] at (v3) {$v_3$};
 \node[below right] at (v4) {$v_4$}; \node[left] at (v5) {$v_5$};
 \node[right,xshift=1pt] at (a) {$a$}; \node[above right] at (b) {$b$};
 \node at (0.95,0.3) {$Q_1$}; \node at (-0.95,0.3) {$Q_2$};
 \node at (0.75,-1.3) {$T_1$}; \node at (-0.75,-1.3) {$T_2$};
 \node[align=center] at (0,-3.3) {(a) type $3^34^25$;\\ the outer face is the pentagon};
\end{scope}
\begin{scope}[xshift=7cm]
 \coordinate (L1) at (-1.1,-1.9); \coordinate (P1p) at (-2.2,0.3); \coordinate (Qp) at (0,2.1); \coordinate (P2p) at (2.2,0.3);
 \coordinate (L2) at (1.1,-1.9); \coordinate (P1m) at (-0.85,-0.45); \coordinate (Qm) at (0,0.45); \coordinate (P2m) at (0.85,-0.45);
 \fill[gray!25] (L1)--(P1p)--(Qp)--(Qm)--(P1m)--cycle;
 \fill[gray!10] (L2)--(P2p)--(Qp)--(Qm)--(P2m)--cycle;
 \draw[thick] (L1)--(P1p)--(Qp)--(P2p)--(L2)--cycle;
 \draw[thick] (L1)--(P1m)--(Qm)--(P2m)--(L2) (P1p)--(P1m) (P2p)--(P2m);
 \draw[line width=2.2pt] (Qp)--(Qm);
 \foreach \p in {L1,L2,P1p,Qp,P2p,P1m,Qm,P2m} \node[v] at (\p) {};
 \node[below left] at (L1) {$L_1$}; \node[below right] at (L2) {$L_2$}; \node[left] at (P1p) {$P_1^+$};
 \node[right] at (P2p) {$P_2^+$}; \node[above] at (Qp) {$Q^+$}; \node[below right] at (P1m) {$P_1^-$};
 \node[below left] at (P2m) {$P_2^-$}; \node[below,yshift=-2pt] at (Qm) {$Q^-$};
 \node at (0,-1.45) {$\Pi_-$}; \node[left] at (-1.75,-1.1) {end 1}; \node[right] at (1.75,-1.1) {end 2};
 \node[align=center] at (0,-3.3) {(b) type $3^24^25^2$;\\ the outer face is $\Pi_+$};
\end{scope}
\end{tikzpicture}
\caption{Schlegel diagrams of the two types Lindelöf left open. In (a) the dashed line marks the reflection of
Lemma~\ref{lem:sym}, which fixes $a$, $b$, $v_4$ and swaps the two sides; Section~\ref{sec:d} proves that every
centroid-tangent realisation has it. In (b) the two pentagons share the edge $L_1L_2$; each end (shaded), a triangle
$L_iP_i^+P_i^-$ and a quadrilateral, determines its half of the bold middle edge $Q^+Q^-$, and the two must agree
(Section~\ref{sec:c}).}
\label{fig:types}
\end{figure}

Both proofs use the same two facts about a polyhedron circumscribed about the unit sphere centred at~$O$. A face with
unit outer normal $n$ touches the sphere at $O+n$, so centroid tangency of the face says that its centroid is $O+n$.
For a polygon in its plane, the centroid is the area-weighted average of the centroids
of the triangles in any fan, with signed areas. Throughout, ``tangent'' means at distance one from the centre.

The two proofs are of different kinds. For type $3^34^25$ a short symmetry argument cuts the problem to four
polynomial equations in four unknowns, and an exact elimination, which we have also checked in Lean, leaves one real
solution in the admissible domain, at which two vertices coincide. For type $3^24^25^2$ we use no symmetry. There we reduce to seven necessary
equations in five unknowns on an explicit box and exclude every zero by interval arithmetic, except two degenerate
limits that are handled by a local uniqueness argument.

\section{One pentagon, two quadrilaterals and three triangles}\label{sec:d}

\subsection{Combinatorics}
Let $K$ have this type (Figure~\ref{fig:types}(a)). Counting edges, $2E=3\cdot3+2\cdot4+5=22$, so $E=11$ and, by Euler's formula, $V=7$. Two faces
of a convex polyhedron share at most one edge, so the pentagon meets five distinct faces, one along each of its edges.
Each quadrilateral meets the pentagon along one edge and has its other two vertices off it, so the two vertices $a,b$
off the pentagon are joined by an edge. The five remaining edges join the five pentagon vertices to $a$ or $b$, one
each. Going round the pentagon, a change of endpoint between consecutive pentagon vertices produces a quadrilateral
and no change produces a triangle; there are exactly two changes. So with the pentagon $v_1v_2v_3v_4v_5$ we may
label $a\sim v_1,v_2$ and $b\sim v_3,v_4,v_5$. The faces are the triangles $av_1v_2$, $bv_3v_4$, $bv_4v_5$, the
quadrilaterals $Q_1=av_2v_3b$ and $Q_2=bv_5v_1a$, and the pentagon.

\subsection{Forced symmetry}

\begin{lemma}\label{lem:sym}
If $K$ is centroid-tangent, the reflection $\sigma$ in the bisector plane of the dihedral angle at the edge $bv_4$ is a
symmetry of $K$. It fixes $b$, $v_4$, $a$ and the pentagon's plane, and exchanges $v_3\leftrightarrow v_5$,
$v_2\leftrightarrow v_1$ and $Q_1\leftrightarrow Q_2$.
\end{lemma}

\begin{proof}
The first paragraph is Lindelöf's argument for two adjacent triangles~\cite[\S9]{L99}; the rest extends the
reflection to the whole hexahedron. The centre $O$ is at distance one from both faces at $bv_4$, so it lies on the
bisector plane and $\sigma$ fixes the sphere. It exchanges the planes of $T_1=bv_4v_3$ and $T_2=bv_4v_5$, hence their points of tangency, which are their
centroids: $\sigma\bigl((b+v_4+v_3)/3\bigr)=(b+v_4+v_5)/3$. Since $\sigma$ fixes $b$ and $v_4$, $\sigma(v_3)=v_5$.

No edge line meets the sphere: otherwise both faces at the edge would touch the sphere at the same point of the edge,
which is not the centroid of either. Through a line that misses a sphere there are exactly two tangent planes. The
planes of $T_1$ and $Q_1$ are the two through $bv_3$, and $\sigma$ maps them to the two through $bv_5$, those of $T_2$
and $Q_2$. As $\sigma(T_1)=T_2$, the plane of $Q_1$ goes to that of $Q_2$. In the same way the pentagon's plane and
$T_1$ are the two tangent planes through $v_3v_4$, so the pentagon's plane is fixed.

A reflection taking one plane to another has its mirror parallel to their line of intersection, here the edge $ab$.
That line is mapped to itself, so it lies in the mirror and $\sigma(a)=a$. Now $\sigma(Q_1)$ and $Q_2$ lie in one
plane and share the vertices $a$, $b$, $v_5$. Their fourth vertices $\sigma(v_2)$ and $v_1$ lie on the same ray from
$v_5$, the intersection of the pentagon's plane and the plane of $Q_2$ on the inner side of $T_2$. If they were
different, one quadrilateral would be the other with a triangle added beyond one of its edges, and the two centroids
would differ. Both centroids are the point where the plane of $Q_2$ touches the sphere, so $\sigma(v_2)=v_1$. Hence
the sixth plane, $av_1v_2$, is also fixed. Then $\sigma$ permutes the six face planes and fixes the sphere, so it
permutes the half-spaces containing the sphere, and $\sigma(K)=K$.
\end{proof}

\subsection{Coordinates and the four conditions}

Scale so that the sphere is the unit sphere with centre $O=(0,0,1)$ and the pentagon lies in $Z=0$, so that it
touches the sphere at its centroid $(0,0,0)$. Take the mirror of Lemma~\ref{lem:sym} to be $Y=0$ and write $V=v_4$,
$U_\pm=v_3,v_5$, $W_\pm=v_2,v_1$, $M=b$ and $N=a$:
\[
 V=(v,0,0),\quad U_\pm=(tv,\pm a,0),\quad W_\pm=(-yv,\pm la,0),\quad M=(mv,0,h),\quad N=(nv,0,k),
\]
with $v,a,l,h,k>0$ and $x=v^2$. The faces are the triangles $VMU_\pm$ and $NW_+W_-$, the quadrilaterals
$U_\pm W_\pm NM$ and the pentagon $VU_+W_+W_-U_-$. Convexity of the pentagon gives $-y<t<1$. Triangulating it from
$V$, every triangle has centroid with $X$ coordinate at least $v(1-2y)/3$, and some strictly more; the pentagon's
centroid has $X=0$, so $y>1/2$.

\emph{Triangles.} For $VMU_+$ the vector from $O$ to the centroid is $c=((1+t+m)v,a,h-3)/3$. Tangency at the centroid
says $c\cdot(Q-O)=1$ for each vertex $Q$ and $|c|=1$. The conditions at $V$ and $U_+$ and the norm give
\[
 (1+t+m)x=h,\qquad a^2=(1-t)h,\qquad h=\frac{(5+t)x}{1+x},
\]
and the condition at $M$ then holds automatically, since $\sum_Q c\cdot(Q-O)=3|c|^2$. In the same way $NW_+W_-$ gives
\[
 k=\frac{6y^2x}{1+y^2x},\qquad n=2y-\frac{k}{xy},\qquad m=\frac hx-1-t .
\]
In particular $t>-5$.

\emph{Pentagon.} The centroid of the pentagon has $X=0$. By the shoelace formula its first moment in $X$ is
$v^2aB/3$, so
\begin{equation}\label{eq:B}
 B=(1-t)(1+2t)+(t+y)\bigl(2t-y+l(t-2y)\bigr)=0 .
\end{equation}

\emph{Quadrilateral.} Put $p=l-1$, $q=t+y$, $D=tl+y$ and $r=(D-pm)/h$. The plane through $U_+$, $W_+$ and $M$ is
$pX/v+qY/a+rZ=D$. The vertex $N$ lies on it, the plane is tangent, and the $Y$ coordinate of the quadrilateral's
centroid equals that of the point of tangency, which is $q/(a(D-r))$:
\begin{align}
 P&=pn+rk-D=0, \label{eq:P}\\
 T&=\frac{p^2}{x}+\frac{q^2}{(1-t)h}+2rD-D^2=0, \label{eq:T}\\
 Y&=\bigl(A_1(1+l)+A_2\bigr)(1-t)h(D-r)-3(A_1+A_2)q=0, \label{eq:Y}
\end{align}
where $A_1=(t+y)k$ and $A_2=(t-n)h+(m-t)k$ are the double areas, divided by $v$, of the triangles $U_+W_+N$ and
$U_+NM$ projected to the plane $Y=0$. The projection is nonsingular because $q>0$, the two triangles' $Y$ centroids are
$a(1+l)/3$ and $a/3$, and we used $a^2=(1-t)h$. Condition~\eqref{eq:T} is $(D-r)^2=p^2/x+q^2/a^2+r^2$, the distance
from $O$. The second in-plane centroid condition of the quadrilateral is not needed.

\subsection{Elimination}

\begin{proposition}\label{prop:elim}
Let $x>0$, $y>1/2$, $-y<t<1$, $t>-5$, and suppose \eqref{eq:B}, \eqref{eq:P}, \eqref{eq:T} and \eqref{eq:Y} hold,
with $h,k,m,n,r$ as above. Then $h=k$ and $m=n$.
\end{proposition}

So $M=N$, which is impossible for a hexahedron, and Theorem~\ref{thm:d} follows. The hypotheses are not vacuous: the four
conditions hold at $y=(1+\sqrt5)/4$, $t=y-\tfrac12$, $x=12-4\sqrt5$, $l=(\sqrt5-1)/2$, where $h=k=4$ and $m=n=0$. (Its conjugate under $\sqrt5\mapsto-\sqrt5$ is also a real solution, with $y<0$,
outside the domain.)

\begin{proof}
Clear denominators in \eqref{eq:P}, \eqref{eq:T}, \eqref{eq:Y}; all of them are products of $x$, $y$, $1+x$, $1+y^2x$,
$1-t$ and $5+t$, which are nonzero. Call the numerators $P_0$, $T_0$, $Y_0$, polynomials in $x,y,t,l$ with integer
coefficients. The polynomial $B$ is linear in $l$ with leading coefficient $(t+y)(t-2y)$. Pseudo-division by $B$ in
$l$ gives polynomials $F,G,I$ in $x,y,t$ with
\[
 F=c_1P_0+d_1B,\qquad (2y-1)(y+1)^2G=c_2T_0+d_2B,\qquad (y+1)(t+y)\,x\,I=c_3Y_0+d_3B,
\]
for explicit polynomials $c_i,d_i$, so $F=G=I=0$. The polynomial $G$ is linear in $x$. Pseudo-division of $F$ and
$I$ by $G$ in $x$ gives $J,L\in\mathbb Z[y,t]$, of degrees $4$ and $8$ in $t$, with
\[
 (t+5)(t+y)(y+1)^2J=e_1F+e_1'G,\qquad (t-1)(t+5)^2(2y-1)(y+1)^2L=e_2I+e_2'G .
\]
All the factors on the left are nonzero in the domain, so $J=L=0$. A Bezout identity $UJ+VL=R$ in $\mathbb Z[y,t]$,
with $U,V$ explicit, gives
\[
 R=6\,y^2(2y-1)^7(y+1)^{14}\,(4y^2-2y-1)^2 f_5^2f_{12}^2=0,
\]
where
\begin{align*}
 f_5&=48y^5-16y^4+592y^3+228y^2+572y-53,\\
 f_{12}&=8192y^{12}+2048y^{11}+17408y^{10}+151552y^9+131200y^8-115552y^7-179120y^6\\
 &\quad-33680y^5+46244y^4+29958y^3+7457y^2+698y-2 .
\end{align*}
Both are positive for $y>1/2$. With $y=z+\tfrac12$, every coefficient of $f_5$ is positive, and $f_{12}-1000$ is an
explicit sum $s_0(z)+z\,s_1(z)$ of squares of polynomials with nonnegative rational weights. Hence $4y^2-2y-1=0$.
Modulo this quadratic, the greatest common divisor of $J$ and $L$ in $t$ is $t-y+\tfrac12$, and an explicit
combination of $J$, $L$ and $4y^2-2y-1$ equals $t-y+\tfrac12$; so $t=y-\tfrac12$. Write $G=g_1x+g_0$. At these values
$g_1$ reduces to $-\tfrac{15}{8}y-\tfrac5{16}$, whose product with its conjugate is $-125/256$, so $g_1\neq0$, and $x$
is determined. Finally $g_1\bigl((5+t)(1+y^2x)-6y^2(1+x)\bigr)$ and $g_1^2$ times the numerator of $m-n$ are
combinations of $G$, $t-y+\frac12$ and $4y^2-2y-1$, which gives $h=k$ and $m=n$.
\end{proof}

All the identities in this proof are checked exactly in Lean~4 (Section~\ref{sec:ver}). The original computation,
by resultants rather than pseudo-division and with a greatest common divisor at the last step, reaches the same
three factors $4y^2-2y-1$, $f_5$ and $f_{12}$.

\section{Two pentagons, two quadrilaterals and two triangles}\label{sec:c}

\subsection{Combinatorics and general bounds}
Here $E=12$ and $V=8$, all vertices of degree three (Figure~\ref{fig:types}(b)). The two pentagons $\Pi_+$, $\Pi_-$ share an edge $L_1L_2$, and
between them each of the remaining vertices is matched to one on the other side, in order. Each end of this strip is a
triangle $L_iP_i^+P_i^-$ followed by a quadrilateral $P_i^+Q^+Q^-P_i^-$, and the two quadrilaterals share the middle
edge $Q^+Q^-$. So $\Pi_\pm=L_1P_1^\pm Q^\pm P_2^\pm L_2$.

Let the sphere be the unit sphere centred at the origin, and give each face the weight of its area, normalised to sum
one. If $n$ is the random outer unit normal, then
\begin{equation}\label{eq:mom}
 \E n=0,\qquad \E\, nn^{\mathsf T}=\tfrac13 I_3 .
\end{equation}
After multiplying the weights by three this is a decomposition of the identity in John's sense~\cite{Jo}, and the
bound $|Q|\le3$ below is the classical consequence~\cite[Lecture~3]{Ba}; we include the short proofs. The first
identity is the vanishing flux of a constant field. For the second, the divergence theorem applied to the fields
$x_ie_j$ gives the volume times $I_3$; each face contributes its area times $c\,n^{\mathsf T}$ with $c$ its centroid,
and $c=n$; the trace fixes the constant. Consequences: every vertex $Q$ has $|Q|\le3$, from the expectation of
$(1-n\cdot Q)(|Q|+n\cdot Q)\ge0$, and some normal has $X^2\ge1/3$ for each coordinate $X$.

Write the pentagons' normals as $A_\pm=(0,\pm s,-c)$ with $s,c>0$, $S=s^2$, $C=c^2=1-S$. The common edge lies on the
line $Y=0$, $Z=-1/c$, so $C\ge1/9$. On $\Pi_\pm$ use the height $\tau=2(1+cZ)/(3S)$, which is $0$ on the common edge,
so that $(Y,Z)=(\pm\tfrac32 s\tau,(\tfrac32S\tau-1)/c)$. The point of tangency has $\tau=2/3$, so the pentagon's mean
height is $2/3$, and triangulating from a highest vertex shows that every vertex has $\tau<2$. Some face normal has
$Z\ge1/3$, and it is a point of the polyhedron, so $1+c/3<3S$; hence $C<39/64$.

\subsection{One end determines its half of the middle edge}
Fix an end, direct $X$ outwards along the common edge, and let $a=M+E$, $b=M-E$ be the heights of $P^+$, $P^-$. Its
triangle has normal
\[
 n=(X,sE,B/c),\qquad B=SM-1,\qquad X^2=\frac{SH}{C},\qquad H=Cab-(M-1)^2>0,
\]
by its centroid condition; $\tfrac12<M<2$ and $|E|<1$. Put
\[
 D=8M-4-3Sab,\quad F=2M-3Sab,\quad r=1+\frac{2F}{D},\quad j=r-\frac4D,\quad \lambda=\frac{2Sab}{D}.
\]
Then $D=4H+SM^2+(3+C)E^2>0$. The vector
$T=\bigl(\tfrac1{Sa}+\tfrac1{Sb}-3\bigr)n-\tfrac1{Sa}A_--\tfrac1{Sb}A_+$ satisfies $T\cdot Q=0$ on the line
$P^+P^-$, $n\cdot T=-1$ and $|T|^2=D/(Sab)$, so the second tangent plane through $P^+P^-$, which is the
quadrilateral's, has normal
\[
 n'=n+\lambda T=(rX,\ sjE,\ B_2/c),\qquad B_2=rB+\frac{4CM}{D}.
\]
In affine coordinates on that plane in which the triangle is the unit chart, the quadrilateral is
$(0,0),(1,0),(u,f),(0,g)$ with $u=1+rf$, $v=1+rg$, and its area is $k=f+g+rfg$ times that of the triangle. Its two
centroid conditions give, with
\[
 p=\frac{2(F+3b-2)}{D},\qquad q=\frac{2(F+3a-2)}{D},\qquad N=pq,
\]
\[
 W=\tfrac12\Bigl(p+q-N+\sqrt{(p-q)^2+N(2p+2q+N)}\Bigr),
\]
the values $f=p/W$, $g=q/W$, $k=1+N/W$ and $w=uv=1+rk$. The heights of $Q^\pm$ are $U=au$ and $V=bv$, and with
$R=4Cab/D$ the scaled horizontal coordinates $cX/s$ of $Q^\pm$ are $X_U/\sqrt H$ and $X_V/\sqrt H$, where
\[
 X_U=M-1-\tfrac32\bigl[U(B+CE)+Rf\bigr],\qquad X_V=M-1-\tfrac32\bigl[V(B-CE)+Rg\bigr].
\]
The end vertex $L$ is at $(M-1)/\sqrt H$. These formulas follow from the centroid conditions of the triangle and the
quadrilateral and from the incidences; Appendix~\ref{app:c} derives them.

\subsection{Seven equations in five unknowns}
Label the ends $1$, $2$. If $r<0$ at both ends then $U<a_1,a_2$, so on $\Pi_+$ the middle vertex $Q^+$ would have
smaller height than both its neighbours while the height has its minimum $0$ on the common edge; a linear function on
a convex polygon has no such vertex. So we may take $r_1\ge0$, and, swapping the pentagons, $E_1\ge0$. The unknowns
$(C,M_1,E_1,M_2,E_2)$ lie in
\[
 [7/64,\,39/64]\times[1/2,2]\times[0,1]\times[1/2,2]\times[-1,1].
\]
The middle edge is shared and the two local $X$ axes point in opposite directions, so with $\Delta$ the difference and
$\Sigma$ the sum of the values at the two ends,
\[
 F_0=\Delta\frac{U+V}2=0,\quad F_1=\Delta\frac{U-V}2=0,\quad F_2=\Sigma\frac{X_U+X_V}{2\sqrt H}=0,\quad
 F_3=\Sigma\frac{X_U-X_V}{2\sqrt H}=0 .
\]
The centroid conditions of the pentagons enter through \eqref{eq:mom}. The polynomials $(Z+c)(3Z-1/c)$,
$3X^2-(1+Z/c)$ and $Y(Z+c)$ in the components of a normal have mean zero and vanish at $A_\pm$. The triangle's area is
a common constant times $ab/X$ at both ends and the quadrilateral's is $k$ times that, so, after cancelling common
positive factors,
\[
 F_4=\Sigma\frac{Z\!Z}{w\sqrt H}=0,\quad F_5=\Sigma\frac{X\!X}{w\sqrt H}=0,\quad F_6=\Sigma\frac{Y\!Z}{w\sqrt H}=0,
\]
with $Z\!Z=(M-1)(3B-1)+k(M_2'-1)(3B_2-1)$, $X\!X=3H(1+kr^2)-(M-1+k(M_2'-1))$, $Y\!Z=E\bigl((M-1)+kj(M_2'-1)\bigr)$ and
$M_2'=(1+B_2)/S$. Finally one of the four non-pentagon normals has $X^2\ge1/3$.

\begin{proposition}\label{prop:cert}
Consider the points of the box at which $H$, $W$ and $w$ are positive at both ends, so that the equations are
defined, and at which $F_0=\dots=F_6=0$ and the remaining bounds hold with the inequalities taken non-strictly: all
heights in $[0,2]$, $p,q\ge0$, $r_1\ge0$, the bound $(9C-1)H\ge S(M-1)^2$ at both ends, and some non-pentagon normal
with $X^2\ge1/3$. Every such point lies in one of the two boxes $\mathcal B$, $\mathcal P$ of radius $2^{-18}$ about
the dyadic centres
\begin{gather*}
 2^{-30}(178956971,\,2^{30},\,214748365,\,2^{30},\,-214748365),\\
 2^{-30}(357913941,\,1568366726,\,579116922,\,1568366726,\,579116922).
\end{gather*}
These boxes contain respectively
\[
 b_*=(\tfrac16,1,\tfrac15,1,-\tfrac15),\qquad p_*=(\tfrac13,\mu,2-\mu,\mu,2-\mu),\quad \mu=\tfrac{11-\sqrt5}6 ,
\]
and the only common zero of $F_0,\dots,F_4$ in $\mathcal B$ is $b_*$, and in $\mathcal P$ is $p_*$.
\end{proposition}

The point $b_*$ satisfies all seven equations: at both ends $H=4/25$, $r=\tfrac12$, $k=1$, $w=\tfrac32$ and
$U=V=\tfrac65$, $Z\!Z$ and $X\!X$ vanish and the two $Y\!Z$ terms cancel. But both end vertices $L_i$ have horizontal
coordinate $(M_i-1)/\sqrt{H_i}=0$, so the common edge $L_1L_2$ has length zero. At $p_*$ the height $a=2$ violates
the strict bound $\tau<2$. A hexahedron of type $3^24^25^2$ has a common edge of positive length and all heights
below $2$, so Theorem~\ref{thm:c} follows. The proof of Proposition~\ref{prop:cert} is a computation in two parts;
Appendix~\ref{app:c} gives every bound it uses.

\emph{Global part.} The box is bisected in every coordinate, to depth $22$. On each sub-box every quantity above is
enclosed by interval arithmetic in IEEE binary64, with every endpoint rounded outwards, and from depth $5$ also by
first-order Taylor models where these are defined (where a Taylor model meets a nonpositive denominator or square
root argument it is dropped and the interval enclosure alone is used); a sub-box is discarded only when some enclosure excludes a required value. A further
enclosure handles the end where $b$ is small, where $1/\sqrt H$ is singular. At depth $22$ the $625$ surviving
sub-boxes all lie in $\mathcal B\cup\mathcal P$, with $586$ in $\mathcal B$ and $39$ in $\mathcal P$.

\emph{Local part.} On $\mathcal P$, interval Gaussian elimination of the Jacobian of $(F_0,\dots,F_4)$ finds no
pivot interval containing zero. Every matrix in the family is therefore nonsingular; if there were a second zero, the
average of the Jacobian along the segment joining the two would be such a matrix and would annihilate their nonzero
difference. So $p_*$ is the only zero there. At $b_*$ the Jacobian is singular. There we use $G=6F_4+13F_1+4F_2$,
which vanishes with its gradient at $b_*$. Any other zero $b_*+d$ in $\mathcal B$ has $d$ in the kernel of a matrix
from the interval family of the first three Jacobian rows, by the same averaging; interval elimination gives a basis
of these kernels, and the Hessian of $G$ restricted to them has entries in $[561,650]$, $[-6,47]$ and $[70,97]$, hence
a positive determinant. Integrating twice along the segment, $G(b_*+d)>0$, a contradiction. The local computation uses
exact rational and algebraic arithmetic (SymPy) for the centres and integer interval arithmetic in units of
$2^{-90}$, rounded outwards, on the boxes.

\section{Verification}\label{sec:ver}

\emph{Type $3^34^25$.} The Lean~4 formalisation (Lean 4.36.0, Mathlib, standard axioms only, no \texttt{sorry})
states Proposition~\ref{prop:elim} with $h,k,m,n,r,A_1,A_2$ defined by the formulas of Section~\ref{sec:d} and the
four conditions in the rational form printed above, and proves $h=k$ and $m=n$ (\texttt{typeD\_degenerate}). It
contains the pseudo-division identities, the Bezout certificate, the positivity of $f_5$ and $f_{12}$ for $y>1/2$, and
the final steps, checked by Lean's algebraic tactics (\texttt{linear\_combination}, \texttt{positivity},
\texttt{nlinarith} and others). Six false variants (the
positivity of $f_5$ or $f_{12}$ for all $y>0$, the conclusions $h=2k$, $m=n+1$, and $m=n$ with $l=1$, and the
statement without condition~\eqref{eq:P}) each fail with an elaboration error, not a timeout. The geometric
derivation of the four conditions is not formalised. We checked it with code that shares nothing with the
elimination: we solve for the plane through $U_+$, $M$, $N$, impose that $W_+$ lies on it and that it is tangent, and
at $252$ random admissible solutions of these two conditions \eqref{eq:P} and \eqref{eq:T} have absolute value at most
$2\times10^{-38}$ in $40$-digit arithmetic; at the $4$ roots found of our own $Y$-centroid residual on that surface,
\eqref{eq:Y} is below $5\times10^{-28}$; and on $50$ random pentagons the shoelace first moment in $X$ equals
$v^2aB/3$.

\emph{Type $3^24^25^2$.} The global part is a C++ program; the local part is a Python program. We audited both
against Appendix~\ref{app:c}, and a second build reproduced the output exactly. Independently of that code, the
one-end formulas were compared with a direct construction (pentagon planes, the triangle from its centroid, the second
tangent plane through $P^+P^-$, and $Q^\pm$ solved from the quadrilateral's centroid) at $83$ random ends with real
solutions; two further samples had no real reconstruction and were discarded. The identities are algebraic, so all $83$ test them; $31$ of
the ends are also geometrically admissible. The largest discrepancy in any reconstructed quantity was
$2\times10^{-49}$ in $50$-digit arithmetic, and the area-weighted moment sums equal $c_J(C)\,abJ/\sqrt H$ for
$J=Z\!Z,X\!X,Y\!Z$, with a multiplier $c_J(C)$ that depends only on $C$ and $J$. The type $3^24^25^2$ proof is
computer-assisted and is not formalised in Lean.

All programs, their outputs, the Lean file and its mutation logs are in the accompanying archive, with instructions in
its \texttt{README.md}. The two independent check scripts exit with an error if a check fails; Codex's scripts check
with assertions and must be run without Python's \texttt{-O}.

\appendix
\section{Details for type \texorpdfstring{$3^24^25^2$}{3\^{}2 4\^{}2 5\^{}2}}\label{app:c}

\emph{The triangle.} The vertices $L$, $P^\pm$ have heights $0$, $a$, $b$, so the centroid
condition gives the $Y$ and $Z$ components of $n$ as stated, and $|n|=1$ gives $X^2=1-SE^2-B^2/C=SH/C$. The
incidences place $L$ at scaled coordinate $(M-1)/\sqrt H$ and $P^\pm$ on their lines; the $X$ component of the
centroid condition then holds automatically, since $\sum_Qn\cdot Q=3|n|^2$. Since $M\ge1/(1+c)$, $\tfrac12<M<2$;
since $0<a,b<2$, $|E|<1$; and $|L|\le3$ gives $(9C-1)H\ge S(M-1)^2$. Substituting $H$ shows
$D=8M-4-3Sab=4H+SM^2+(3+C)E^2$.

\emph{The second tangent plane.} Let
\[
 \xi=\frac{1-A_-\cdot x}{3Sa},\qquad \eta=\frac{1-A_+\cdot x}{3Sb},
\]
affine functions equal to $(1,0)$ at $P^+$ and $(0,1)$ at $P^-$. By substitution, the vector $T$ of
Section~\ref{sec:c} is orthogonal to every point of the line $P^+P^-$, and $n\cdot T=-1$, $|T|^2=D/(Sab)$.
The unit vectors $n'$ with $n'\cdot P^\pm=1$ are therefore $n$ and $n+\lambda T$ with $\lambda=2Sab/D$.
Writing out the components gives $n'=(rX,sjE,B_2/c)$, and with $p=3\xi(n')-1$, $q=3\eta(n')-1$ one finds
$p=2(F+3b-2)/D$, $q=2(F+3a-2)/D$, $p+q=1+r$, $q-p=12E/D$ and $M_2'=M+(ap+bq)/2$.

\emph{The chart.} Let $\zeta=(1-n\cdot x)/(3\lambda)$. As $X>0$, the functions $\xi,\eta,\zeta$ are independent affine
coordinates, and the quadrilateral's plane is $\xi+\eta=1+r\zeta$; this form remains valid when $r=0$. Put
$f=\zeta(Q^+)$ and $g=\zeta(Q^-)$, both positive since neither point lies on the triangle. In the coordinates
$(\xi,\zeta)$ the quadrilateral is $(0,0),(1,0),(u,f),(0,g)$ with $u=1+rf$, $v=1+rg$, and the heights of $Q^\pm$ are
$U=au$, $V=bv$, both positive. Its double area in this chart is $k=f+ug=g+vf=f+g+rfg$. This is also the ratio of its
true area to the triangle's: in the coordinates $(\xi,\eta,\zeta)$ the volume element is a constant multiple of
$d\xi\,d\eta\,d\zeta$; replacing $\zeta$ by the signed distance $1-n\cdot x=3\lambda\zeta$ for the triangle, and $\eta$ by
$1-n'\cdot x=3\lambda(1+r\zeta-\xi-\eta)$ for the quadrilateral, gives the same absolute Jacobian, and the triangle has
double area $1$ in its chart.

\emph{Solving the quadrilateral.} Put $w=uv=1+rk$. The centroid conditions in $\xi,\eta,\zeta$, using the triangles of
double areas $f$ and $ug$, are
\[
 p=\frac fk+u-1=\frac{fw}k,\qquad q=\frac{gw}k,\qquad 1=3\zeta(n')=f+\frac{ug^2}k=g+\frac{vf^2}k ,
\]
the second pair by symmetry. In particular $0<f,g<1$ and $p,q>0$, and multiplying the last identity by $k$ gives
$k=k^2-wfg$. With $N=pq$ and $W=w/k$ we get $W=w-N$, $f=p/W$, $g=q/W$, $k=1+N/W$, and $k=f+g+rfg$ becomes
\[
 W^2-(p+q-N)W-rN=0 .
\]
The quadratic takes the value $N(p-1-r)=-Nq<0$ at $W=p$, and likewise at $W=q$, while $W>\max(p,q)$; so $W$ is the
larger root, the one displayed in Section~\ref{sec:c}. Also $W=p+q-N/w$, so $W\le p+q$ and $k\le1+\min(p,q)$.

\emph{The middle edge.} Substituting the heights of $Q^\pm$ in $n\cdot Q^+=1-3\lambda f$ and in the analogous equation
for $Q^-$ gives their scaled coordinates $X_U/\sqrt H$ and $X_V/\sqrt H$ with $R=4Cab/D$. Equivalent forms,
used in the program, are $M_Q=(U+V)/2=M+(M_2'-M)r/W$, $E_Q=(U-V)/2=ET_0$ with $T_0=1+(j-1)r/W$,
\[
 Q_X=\frac{X_U+X_V}2=M-1-\tfrac32\Bigl[M_QB+CEE_Q+\frac{R(1+r)}{2W}\Bigr],
\]
\[
 D_X=\frac{X_U-X_V}2=-\tfrac32E\Bigl[T_0B+CM_Q-\frac{6R}{DW}\Bigr],
\]
which use $ap-bq=2E(j-1)$.

\emph{Moments.} The projection of the triangle to the $YZ$ plane has double area $9sSab/(2c)$, so its true
area is a constant times $ab/X$, the same constant at both ends, and the quadrilateral has $k$ times that
area. Substituting the two normals into the three mean-zero polynomials and cancelling common factors gives
$\Sigma(abJ/\sqrt H)=0$ for $J=Z\!Z,X\!X,Y\!Z$. Since $abw=UV$ is common to both ends' quadrilaterals
and positive, these are equivalent to $F_4=F_5=F_6=0$.

\emph{Tests in the global part.} On each half-box, the program evaluates the formulas above in closed intervals,
intersecting independent enclosures of the same quantity, and discards the box only for disjoint enclosures or an
interval excluding a required value. It requires $a,b,U,V\in[0,2]$, $H,p,q\ge0$, the bound on $L$, the bounds on
squared normal components and $r_1\ge0$; it intersects $D$ with its positive form in $H$; it encloses $W$ by the
larger-root formula and by $[\max(p,q),p+q]$, $k$ by $[1,1+\min(p,q)]$ and $f,g$ by $[0,1]$, and uses the quotient
formulas when the lower bound on $W$ is positive. It then tests the overlap of the two ends' $U$, $V$, their half sum
and half difference, the two ends' values of $abw$ (which equals $UV$), the $X$ coordinates, the three moment equations in both cleared
forms, and the maximum squared $X$ component.

\emph{The singular end.} At the first end let $z=(M-1)/b$. Since $a\le2$, $z\le\tfrac12$, and $p\ge0$ gives
$2(M-1)+3b-3Sab\ge0$, so $z\ge\tfrac32(Sa-1)\ge-\tfrac32$. As $H=b(Ca-bz^2)$,
\[
 \frac{X_V}{\sqrt H}=\frac{\sqrt b}{\sqrt{Ca-bz^2}}\Bigl[z-\tfrac32\bigl((1+rg)(B-CE)+4Cag/D\bigr)\Bigr].
\]
When $b$ is small and the denominator is bounded away from zero, this expression is compared with the negative of its
counterpart at the other end, after clearing that square root; at the other end, when $r<0$, the common $V$ narrows
$g=(1-V/b)/(-r)$. Thresholds in the code only decide when to try this redundant bound.

\emph{Taylor models.} From depth $5$, each quantity is also enclosed as $a_0+\sum_{i=1}^3a_it_i+\epsilon$ with
$|t_i|\le1$ the normalised box coordinates, interval coefficients and $|\epsilon|\le e_a$. With $t(a)=\sum_{i>0}|a_i|$
and $d(a)=t(a)+e_a$ (upper magnitudes), sums add errors; a product has error at most $|a_0|e_b+|b_0|e_a+d(a)d(b)$;
a quotient $c=a/b$ takes its constant and linear terms from formal division and has error at most
$(e_a+|c_0|e_b+d(b)t(c))/\inf b$; and $c=\sqrt a$ has error at most $(e_a+t(c)^2)/(\sqrt{\inf a}+\inf c_0-t(c))$. All
these denominators are checked positive. The combination $G=6F_4+13F_1+4F_2$ is tested as well.

\emph{Arithmetic.} The program uses IEEE-754 binary64 with gradual underflow, correctly rounded basic operations and
square root, no fast-math and floating-point contraction disabled. Each endpoint computation is checked to be finite and then widened by one representable number in the right
direction (\texttt{nextafter}), except for exact operations such as negation. The threshold $1/3$ is
rounded down. Grid endpoints, the centres of $\mathcal B$ and $\mathcal P$ given in Proposition~\ref{prop:cert}, and
their radius $4096\cdot2^{-30}$, are exact dyadic numbers. The program asserts positivity at every division, and accepts no zero by a numerical tolerance. The surviving boxes are checked for containment in
$\mathcal B\cup\mathcal P$, endpoints included.

\section*{Acknowledgement and use of AI}
The author used AI tools in this work. OpenAI's Codex (GPT-6.3-Astra) found both proofs: the forced symmetry and the
elimination for type $3^34^25$, and the reduction to five unknowns and the interval certificate for type $3^24^25^2$,
with their programs. It also checked the symmetry lemma as written here, found a gap in its first version and gave
the argument for the sixth face that closes it, and searched the literature for later work on the question, and refereed two drafts of this paper.
Anthropic's Claude (Opus~5.5) re-derived every equation independently and checked it numerically, audited the
certificate code, computed the elimination used in the Lean proof and wrote that proof and its mutation tests, searched
\emph{L'Intermédiaire} for an answer, and drafted the text. The author is responsible for the content.

\end{document}